\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{booktabs,array,tabularx}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={What a Planted Solution Gives Away: Known Energies, Hard Witnesses, and Planted Spin Glasses on the Cubic Lattice},pdfauthor={Yan Ru Pei},pdfkeywords={planted solutions, spin glass benchmarks, cut polytope, cycle relaxation, frustrated loops, tile planting, NP-completeness, exponential time hypothesis, frustration index}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\CUT}{\mathrm{CUT}}
\newcommand{\MET}{\mathrm{MET}}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\SA}{\mathrm{SA}}
\newcommand{\TILE}{\textup{\textsc{Tile}}}
\newcommand{\NAE}{\mathrm{NAE}}
\newcommand{\F}[1]{\mathrm{F}_{#1}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{What a Planted Solution Gives Away:\\ Known Energies, Hard Witnesses, and\\ Planted Spin Glasses on the Cubic Lattice}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad
ORCID~\href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24030324}{doi:10.5281/zenodo.24030324}}

\begin{document}
\maketitle

\begin{abstract}
Planted spin-glass instances, whose ground state is known by construction, are standard benchmarks for quantum
annealers and Ising machines. We ask what a planted solution gives away, in terms of the cut polytope and
computational complexity. Gauged to the planted state, frustrated-loop instances are exactly the conic combinations
of cycle-inequality facet normals of the cut cone and ferromagnetic bonds, so the cycle relaxation is tight on them;
for tile planting the energy is even known outright. What can remain hard is finding a ground state, and we show
that it does. Deciding whether a three-dimensional tile instance is planted is NP-complete with four of its six cell
classes, and finding a ground state then takes time $2^{\Theta(N^{2/3})}$ for $N$ spins under the exponential time
hypothesis; a recent preprint claims to refute that hypothesis, which would void only this lower bound. The decision remains NP-complete on the benchmark's own two-class mixture, and finding a ground state
remains NP-hard for frustrated loops with $\pm1$ couplings on the cubic torus. Cells with at most two ground-state pairs, by contrast, give a linear system
over the two-element field. Finally, loop planting caps frustration at one over the girth, and the supremum of a
graph's weighted frustration is its maximum over the facets of the cut cone.

\medskip\noindent\textbf{Keywords:} planted solutions, spin-glass benchmarks, cut polytope, cycle relaxation, frustrated
loops, tile planting, NP-completeness, exponential time hypothesis, frustration index.
\end{abstract}

\section{Introduction}\label{sec:intro}

A planted spin-glass instance is an Ising Hamiltonian built so that its ground state $s^*$ is known to the
constructor. Such instances are the benchmarks of record for quantum annealers and other Ising machines, because a
solver's output can be checked against $s^*$ at sizes far beyond exact enumeration. Prominent constructions include:
\begin{itemize}
\item frustrated loops on hardware graphs~\cite{Hen2015,King2015};
\item patch planting~\cite{Wang2017patch};
\item tile planting on the cubic and square lattices~\cite{Hamze2018,Perera2020};
\item frustrated loops on restricted Boltzmann machines (RBMs)~\cite{Pei2020};
\item the Wishart planted ensemble~\cite{Hamze2020};
\item equation planting and planted XORSAT~\cite{Hen2019,Kowalsky2022};
\item posiform planting~\cite{Hahn2023}.
\end{itemize}
Generator suites such as Chook~\cite{Perera2020chook} collect several of them.

Without planting, finding a ground state of the three-dimensional Ising spin glass is
NP-hard~\cite{Barahona1982}. For planted families, hardness is almost always asserted empirically, through the
time to solution of simulated annealing, parallel tempering, population annealing or an annealer. Several families were later found to be easy for
reasons specific to them:
\begin{itemize}
\item planar instances are solved exactly by matching~\cite{Mandra2017};
\item frustrated cluster loops reduce to an effectively planar problem~\cite{Mandra2018};
\item loop instances on D-Wave's Chimera hardware graph are easy for integer-programming solvers~\cite{Coffrin2019};
\item planted XORSAT is solved by Gaussian elimination~\cite{Kowalsky2022};
\item tile planting leaks its sign structure to a simple attack~\cite{Li2026}.
\end{itemize}

This paper asks what a planted solution gives away in general. We restate the constructions in standard
complexity-theoretic terms and separate three questions the benchmarking literature tends to conflate:
\begin{enumerate}
\item \emph{energy}: is the ground-state energy $E_0$ hard to compute?
\item \emph{witness}: is a ground-state configuration hard to find?
\item \emph{average case}: are typical instances of the ensemble hard?
\end{enumerate}

\paragraph{What is given away: tightness.}
Gauge the planted state to the all-up configuration~$\1$. The couplings for which $\1$ is a ground state form the
dual of the cut cone of the graph (Section~\ref{sec:cones}). A frustrated loop---a cycle with one antiferromagnetic
bond---is exactly the normal of a cycle-inequality facet of the cut cone, hence a generator of its dual. So an instance is frustrated-loop planted if and only if the
cycle relaxation of max-cut (the cycle LP) is tight at its planted state. This is a reformulation of classical cut-polytope duality.
The same holds, at Sherali--Adams level $t+1$, for any planting by pieces of treewidth at most $t$, decomposition
visible or hidden. Tile planting is a special case, because the unit cube is planar.

Under the planting promise, then, the energy is computed by a polynomial-size linear program, and for tile planting
it is known outright as a sum of cell minima. The relaxation cannot certify the promise itself
(Remark~\ref{rem:promise}). When the pieces are $K_5$-minor-free and connected, and each has a unique ground-state
pair, the same LP returns $\pm s^*$ (Proposition~\ref{prop:recovery}). For such pieces, the only room left for hardness
is the witness, and only through degenerate pieces.

\paragraph{Main result: the room is real on the benchmark itself.}
Let \TILE{} be the problem of deciding whether a three-dimensional tile instance, with arbitrary $\pm1$ couplings on
the cells of Hamze et al.~\cite{Hamze2018}, is planted, that is, whether all its unit-cube cells can be at their local minima at once.

\begin{theorem}[informal; Theorems~\ref{thm:tile},~\ref{thm:eth},~\ref{thm:dichotomy} and~\ref{thm:g46},
Corollary~\ref{cor:loops}]
\TILE{} is NP-complete, already when every cell lies in four of Hamze et al.'s classes, and also on their benchmarked
class \texttt{gallus\_46}, which uses only the two classes $\F6$ and $\F{42}$. Consequently:
\begin{enumerate}
\item No polynomial-time algorithm finds a ground state of every planted tile instance unless P${}={}$NP,
although $E_0$ is computable in linear time and the cycle LP equals $E_0$ on planted instances.
\item Under the exponential time hypothesis (ETH), the complexity is $2^{\Theta(N^{2/3})}$ for $N$ spins: there is a
$2^{O(N^{2/3})}$ algorithm, and under ETH none runs in time $2^{o(N^{2/3})}$ (see the caveat below).
\item The same hardness holds for frustrated-loop planting with $\pm1$ couplings on the full cubic torus.
\item Hardness needs local degeneracy. If every cell has at most two ground-state pairs, \TILE{} is a linear
system over $\mathrm{GF}(2)$, so it is in P; adding one four-pair class makes it NP-complete.
\end{enumerate}
\end{theorem}

The dichotomy matches the empirical observation of~\cite{Hamze2018}, made with three different algorithms, that
hardness increases with the mean local ground-state degeneracy.

\paragraph{A caveat on ETH.}
Item~2 is the only result of this paper that depends on the exponential time hypothesis, and a recent unrefereed
preprint~\cite{OpenAI2026ETH} claims to refute that hypothesis: it gives an algorithm that counts the satisfying
assignments of a $k$-CNF formula with $n$ variables and $O(n)$ clauses in time $2^{O(n/\sqrt{\log n})}$. If the
claim holds, the lower bound in item~2 is void as stated, and only weaker transfers of it survive
(Remark~\ref{rem:eth}). The upper bound, the NP-completeness and NP-hardness statements, the dichotomy, and the
results of Sections~\ref{sec:cones}, \ref{sec:energy} and~\ref{sec:frustration} do not use ETH; the hardness
statements rest only on P${}\ne{}$NP.

\paragraph{The dual problem: maximum frustration.}
The same cones govern how frustrated a planted instance can be (Section~\ref{sec:frustration}):
\begin{itemize}
\item A frustrated loop of length~$\ell$ has frustration $1/\ell$, so loop planting is capped at $1/g$ for girth~$g$.
This cap is the true maximum on $K_5$-minor-free graphs, via Seymour's theorem, and by Guenin's theorem on every
signed graph without an odd-$K_5$ minor; the planar case is due to Chen, Li and Wang.
\item The supremum of the weighted frustration of any graph is reached at a single facet of its cut cone: attained
when the facet has full support, approached otherwise.
\item Weighted and $\pm1$ maximum frustration differ already on $K_{4,4}$.
\item Frustration above $1/g$ certifies that an instance is not frustrated-loop planted.
\end{itemize}

\paragraph{Translation table.}
Table~\ref{tab:translation} (Section~\ref{sec:energy}) restates each construction as an object of theoretical computer
science (TCS). It records the algorithm class that defeats its energy and the status of its witness; the caption
notes the average case. Most entries are known
results, credited where they appear; the point of the table is to replace ``hard for heuristic~X'' with a statement
about which algorithm class a construction does or does not defeat.

\paragraph{What is new.}
\begin{itemize}
\item Theorems~\ref{thm:tile},~\ref{thm:eth},~\ref{thm:dichotomy} and~\ref{thm:g46}, together with
Corollary~\ref{cor:loops}, are new as far as we know.
\item So is the facet characterization of maximum weighted frustration (Proposition~\ref{prop:facet}).
\item So is the observation that frustrated-loop and tile benchmarks are cycle-LP tight. That observation is a direct
application of known duality; we found it stated nowhere for planted benchmarks.
\item The remaining statements are known, and we credit them where they appear. The precedence notes behind these
assessments are listed in Appendix~\ref{app:verification}.
\end{itemize}

Two questions in our earlier work are settled by prior results:
\begin{itemize}
\item Ref.~\cite{Pei2020}, Sec.~III.E, asked for the maximum frustration of an RBM. This is the Graham--Sloane bound,
shown sharp by Bowlin~\cite{Bowlin2012}.
\item Ref.~\cite{Pei2020}, Sec.~IV.F, asked whether every planted RBM is a sum of 4-cycle loops. This follows from the
facet theorem of Avis, Imai and Ito~\cite{Avis2006}; see Corollary~\ref{cor:rbm}.
\end{itemize}
Ref.~\cite{PeiDiVentra2022}, Suppl.\ Mat.~D, remarked without proof that finding ground states of tile instances
``appears to be NP-complete''. Theorem~\ref{thm:tile} and Corollary~\ref{cor:search} make this precise: the decision
is NP-complete and the search NP-hard. A footnote in its Suppl.\ Mat.~F calling planted
ground states ``clearly not NP-complete'' is incorrect; see Remark~\ref{rem:promise}.

\paragraph{Organization.}
\begin{itemize}
\item Section~\ref{sec:cones}: planting as conic combinations of cut facets.
\item Section~\ref{sec:energy}: what tightness gives away, and the translation table.
\item Section~\ref{sec:witness}: the hardness theorems.
\item Section~\ref{sec:frustration}: maximum frustration.
\item Section~\ref{sec:discussion}: the average case, recommendations and open problems.
\item Appendix~\ref{app:reduction}: the reduction in detail.
\item Appendix~\ref{app:verification}: the computational checks.
\end{itemize}

\section{Planting as conic combinations of cut facets}\label{sec:cones}

\paragraph{Setting.}
Let $G=(V,E)$ be a finite simple graph. An instance is a coupling vector $W\in\R^E$ with Hamiltonian
\begin{equation}\label{eq:H}
H_W(s) = -\sum_{ij\in E}W_{ij}\,s_is_j,\qquad s\in\{\pm1\}^V .
\end{equation}

\paragraph{Cut vectors.}
For $S\subseteq V$ let $\delta(S)\in\{0,1\}^E$ be the indicator of the edges with exactly one endpoint in $S$. If $s$
is $-1$ exactly on $S$, then
\[
H_W(s) = -\sum_e W_e + 2\,W\cdot\delta(S).
\]

\paragraph{Gauge.}
A gauge (switching) by $t\in\{\pm1\}^V$ maps $W$ to $W^t_{ij}=W_{ij}t_it_j$. It maps ground states bijectively, by
$s\mapsto st$, and preserves the frustration defined in Section~\ref{sec:frustration}. Every instance can be gauged
so that $\1$ is a ground state. A planted instance with planted state $s^*$ is studied in the gauge $t=s^*$.

\begin{definition}[planted cone, loop cone]\label{def:cones}
We use the following cones.
\begin{enumerate}
\item The \emph{planted cone} of $G$ is
\[P(G)=\{W:\ \1\text{ minimizes }H_W\}=\{W:\ W\cdot\delta(S)\ge0\ \forall S\}.\]
This is the dual $\CUT(G)^*$ of the cut cone $\CUT(G)=\mathrm{cone}\{\delta(S)\}$.
\item A \emph{loop atom} for a cycle $C$ of $G$ and an edge $f\in C$ is $l_{C,f}=\1_C-2\,\1_f$. It is ferromagnetic
on $C\setminus f$ and antiferromagnetic on $f$.
\item The \emph{loop cone} is $K(G)=\mathrm{cone}\{l_{C,f}\}+\R^E_{\ge0}$.
\item An instance is \emph{frustrated-loop planted} if some gauge maps it into $K(G)$.
\end{enumerate}
\end{definition}

Summing frustrated loops, each minimized by the planted state, is the generator of Hen et al.~\cite{Hen2015}. It is
also the generator of the frustrated-loop parts of~\cite{King2015,Pei2020}. Ferromagnetic edges are the
$\R^E_{\ge0}$ part.

Let $\MET(G)\subseteq[0,1]^E$ be the metric polytope. It is cut out by the cycle inequalities
\[
\sum_{e\in F}x_e-\sum_{e\in C\setminus F}x_e\le|F|-1\qquad\text{for every cycle }C\text{ and odd }F\subseteq C.
\]
Let $\MET_c(G)=\{y\ge0:\ y_f\le y(C\setminus f)$ for every cycle $C$ and $f\in C\}$ be the metric cone. The \emph{cycle LP} is
\[
\LP(W)=\min_{x\in\MET(G)}\bigl(-\textstyle\sum_eW_e+2\,W\cdot x\bigr)\le\min_sH_W(s).
\]

\begin{proposition}[loop planting is cycle-LP tightness]\label{prop:duality}
For every $G$ and $W$: $W\in K(G)$ if and only if $\LP(W)=H_W(\1)$. Equivalently, $K(G)=\MET_c(G)^*$. Since $\LP$ is
gauge-invariant, every frustrated-loop planted instance has $\LP(W)=E_0$, the ground-state energy.
\end{proposition}

\begin{proof}
\emph{Step 1.} $\LP(W)=H_W(\1)$ means $W\cdot x\ge0$ on $\MET(G)$, because $x=0$ corresponds to $\1$.

\emph{Step 2.} The tangent cone of $\MET(G)$ at $0$ is $\MET_c(G)$:
\begin{itemize}
\item the inequalities with $|F|\ge3$, and $x\le1$, are slack at $0$;
\item the inequalities with $|F|=1$, and $x\ge0$, are homogeneous.
\end{itemize}
So $W\cdot x\ge0$ on $\MET(G)$ if and only if $W\cdot y\ge0$ on $\MET_c(G)$.

\emph{Step 3.} By Farkas' lemma the dual of $\MET_c(G)=\{y:\ e_e\cdot y\ge0,\ l_{C,f}\cdot y\ge0\}$, where the $e_e$ are the unit vectors, is the cone
generated by the $e_e$ and the $l_{C,f}$, which is $K(G)$.

\emph{Step 4 (gauge invariance).} The map $x\mapsto x\oplus\delta(T)$, which replaces $x_e$ by $1-x_e$ on $\delta(T)$,
maps $\MET(G)$ onto itself, because $|C\cap\delta(T)|$ is even for every cycle $C$. So $\LP$ is gauge-invariant.
\end{proof}

This is the classical duality between the metric cone and feasible multiflows: the ``Japanese theorem'' of Iri and
of Onaga and Kakusho, see~\cite[Thm.~5.2]{DezaLaurent1994}. A loop atom is a unit of demand on $f$ routed along
$C\setminus f$. Equivalently, a loop-atom decomposition is the tree-agreement certificate of MAP inference~\cite{WJW2005,SGJ2011}.

The cycle LP is solvable in polynomial time by shortest-path separation of the cycle
inequalities~\cite[p.~169]{BarahonaMahjoub1986}. Chordless cycles suffice~\cite[Thm.~3.3]{BarahonaMahjoub1986}.

\begin{corollary}[when loops are everything]\label{cor:seymour}
$K(G)=P(G)$ if and only if $G$ has no $K_5$ minor.
\end{corollary}

\begin{proof}
Since $\CUT(G)\subseteq\MET_c(G)$, we have $K(G)\subseteq P(G)$. Equality of the duals is equivalent to
$\CUT(G)=\MET_c(G)$. By Seymour's theorem, as stated in~\cite[p.~169]{BarahonaMahjoub1986}, this holds if and only
if $G$ has no $K_5$ minor.
\end{proof}

In particular, the unit cube $Q_3$ and the 4-cycle are planar, so every cell Hamiltonian of tile
planting~\cite{Hamze2018,Perera2020}, gauged to the planted state, lies in the loop cone of its cell. Cells are
edge-disjoint, and a loop atom of a cell extends by zero to one of the lattice. Hence:

\begin{corollary}\label{cor:tile-in-loop}
Every tile-planted instance is frustrated-loop planted. In the planted gauge it is a sum of loop atoms of unit cubes
or plaquettes, plus ferromagnetic edges.
\end{corollary}

For the cube this does not need Seymour's theorem: all 63 $\pm1$ couplings of $Q_3$ with $\1$ among their minimizers
are checked to lie in $K(Q_3)$ by linear programming (Appendix~\ref{app:verification}).

\paragraph{Restricted Boltzmann machines.}
For the complete bipartite graph $K_{n,m}$ the chordless cycles are the 4-cycles. The question of~\cite[Sec.~IV.F,
statement~(7)]{Pei2020}, whether every planted RBM is a conic combination of 4-cycle loop atoms and a non-negative
matrix, is therefore the question $K(K_{n,m})=P(K_{n,m})$. In cut-polytope language it is the facet question for
Bell inequalities settled by Avis, Imai and Ito~\cite{Avis2006}.

\begin{corollary}[{\cite[Thms.~9 and~11]{Avis2006}}]\label{cor:rbm}
$K(K_{n,m})=P(K_{n,m})$ if and only if $\min(n,m)\le3$.
\end{corollary}

For $\min(n,m)\le3$, $K_{n,m}$ has treewidth at most~3 and hence no $K_5$ minor. For $n,m\ge4$, contracting a
matching of three edges of $K_{4,4}$ gives $K_5$. The following explicit instance answers~\cite{Pei2020} as posed,
including its frustration qualifier $f\le\frac14$.

\begin{example}\label{ex:rbm}
Index rows by visible units $v_0,\dots,v_3$ and columns by hidden units $h_0,\dots,h_3$, and let
\[
W=\begin{pmatrix}2&-1&-1&1\\0&2&-1&1\\0&0&2&1\\1&1&1&-1\end{pmatrix}.
\]
Then:
\begin{itemize}
\item $\1$ is a ground state: $H_W(\1)=-8$ is the minimum over all $2^8$ states.
\item The frustration is $f(W)=4/16=\frac14$.
\item $W\notin K(K_{4,4})$. Map $v_0,h_0\mapsto A$, $v_1,h_1\mapsto B$, $v_2,h_2\mapsto C$, $v_3\mapsto D$ and
$h_3\mapsto E$. Let $y$ be the pull-back of the path metric of $K_{2,3}$ with parts $\{A,B,C\}$ and $\{D,E\}$. Then
$y\in\MET_c(K_{4,4})$ and $W\cdot y=-2<0$.
\end{itemize}
$W$ is the pentagonal facet of $K_5$, lifted along the contracted matching. The variant $11W+\1$ has a unique ground-state pair, $f\approx0.217$, and is also outside $K(K_{4,4})$.
\end{example}

\section{What tightness gives away}\label{sec:energy}

\paragraph{Local planting in general.}
Write $H=\sum_kH_k$, where each piece $H_k$ depends only on the spins in $R_k\subseteq V$. Its pair terms lie on edges
$E_k$ inside $R_k$, and the graph $(R_k,E_k)$ has treewidth at most~$t$. Pieces may overlap, so couplings add, and
the solver sees only $H$. Let $\SA_r$ denote the Sherali--Adams relaxation of level~$r$: locally consistent
distributions on all sets of at most $r$ spins.

\begin{proposition}[{local certificate; cf.~\cite{WJW2005,SGJ2011,BienstockOzbay2004}}]\label{prop:sa}
If $s^*$ minimizes every piece $H_k$, then $\SA_r(H)=H(s^*)$ for every $r\ge t+1$.

If moreover all fields vanish and every $(R_k,E_k)$ has no $K_5$ minor, then the cycle LP on any graph containing
$\bigcup_kE_k$ already has value $H(s^*)$.
\end{proposition}

\begin{proof}
Restrict an $\SA_r$ solution to the bags of a tree decomposition of $(R_k,E_k)$. Consistency on adjacent bags gives,
by the junction-tree construction, a probability distribution on $\{\pm1\}^{R_k}$ with those bag marginals. Every
term of $H_k$ lies in a bag, so the relaxed value of $H_k$ is an average of $H_k$ and is at least $\min H_k=H_k(s^*)$.
Sum over $k$; the point mass at $s^*$ is feasible.

For the cycle statement, the restriction of $x\in\MET(G)$ to $E_k$ satisfies the cycle inequalities of $(R_k,E_k)$,
and these describe its cut polytope~\cite[Cor.~3.10]{BarahonaMahjoub1986}.
\end{proof}

The single-piece case is the classical exactness of the local polytope on bounded-treewidth
models~\cite{BienstockOzbay2004}; see~\cite[p.~2]{WRS2016}. The multi-piece case is tree agreement. Proposition~\ref{prop:sa}
applies with or without knowledge of the decomposition. So for frustrated loops, tiles, patches and lattice animals
of bounded treewidth, the planted energy is the value of a polynomial-size relaxation.

\begin{proposition}[tile planting]\label{prop:tile-lp}
For every tile instance on the cubic torus (Section~\ref{sec:tiles}), whether or not it is planted,
$\LP(W)\ge E_{\mathrm{cell}}:=\sum_C\min H_C$. Equality holds when it is planted, and then $E_0=\min H=E_{\mathrm{cell}}$. The quantity
$E_{\mathrm{cell}}$ is computable in time $O(N)$.
\end{proposition}

\begin{proof}
The cells are edge-disjoint. The LP objective splits over cells, and on each cell it is bounded below by the cell
minimum, by Proposition~\ref{prop:sa} applied to the single planar cell. If the instance is planted, the planted state
attains $E_{\mathrm{cell}}$.
\end{proof}

\begin{table}[tb]
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{>{\raggedright}p{2.4cm}>{\raggedright}X>{\raggedright}p{2.3cm}>{\raggedright\arraybackslash}p{4.3cm}}
\toprule
Construction & TCS object & Energy $E_0$ & Witness \\
\midrule
Frustrated loops~\cite{Hen2015,King2015} & cycle-facet normals of the cut cone, plus ferromagnetic bonds & cycle LP (under promise) & NP-hard (Rem.~\ref{rem:promise}); LP recovers $\pm s^*$ from pieces with unique ground-state pairs (Prop.~\ref{prop:recovery}) \\
RBM loops~\cite{Pei2020} & 4-cycle facet normals on $K_{n,m}$ & cycle LP (under promise) & NP-hard (Cor.~\ref{cor:loops}; $T_L$ is bipartite) \\
Tile planting, 3D~\cite{Hamze2018} & degree-2 edge CSP on the bcc cell lattice; in the loop cone & known: $\sum_C\min H_C$ & decision NP-complete (Thm.~\ref{thm:tile}), search NP-hard (Cor.~\ref{cor:search}); $2^{\Theta(N^{2/3})}$ under ETH, now disputed (Rem.~\ref{rem:eth}) \\
Tile planting, 2D~\cite{Perera2020} & square-lattice torus (genus 1) & known & P (bounded-genus max-cut~\cite{GLV2001}) \\
Patches, animals~\cite{Wang2017patch,Hamze2018} & bounded-treewidth pieces & SA level $t+1$ & open; NP-hard where the family contains tile instances \\
Equation / XORSAT~\cite{Hen2019,Kowalsky2022} & linear system over GF(2) & Gaussian elimination & Gaussian elimination \\
Wishart~\cite{Hamze2020} & planted $\pm1$ vector in a subspace & $0$ (sum of squares) & lattice reduction in the noiseless model~\cite{Zadik2022}; benchmark precision unchecked \\
Quiet planting~\cite{KrzakalaZdeborova2009} & contiguous planted CSP & no local certificate & Kesten--Stigum / low degree \\
Crypto\-graphic~\cite{Mandra2023} & lattice / LWE type & none & assumed hard \\
\bottomrule
\end{tabularx}
\caption{Planted benchmark constructions in complexity-theoretic terms. ``Energy'' is how $E_0$ is obtained under the
planting promise; ``Witness'' is the complexity of finding a ground state. Average-case hardness is open for every
local row whose witness problem is not in P (Section~\ref{sec:discussion}). Abbreviations: TCS, theoretical computer
science; CSP, constraint satisfaction problem; bcc, body-centred cubic; SA, Sherali--Adams; ETH, exponential time
hypothesis; LWE, learning with errors.}
\label{tab:translation}
\end{table}

\begin{remark}[the promise is not certified]\label{rem:promise}
Tightness at the planted state is a property of planted instances. It does not let a solver recognize one.
\begin{itemize}
\item For a monotone not-all-equal 3-SAT (NAE-3SAT) formula, write each clause $\{a,b,c\}$ as the antiferromagnetic triangle
$s_as_b+s_bs_c+s_as_c$.
\item In the gauge of an NAE solution each triangle is a loop atom, so the instance is frustrated-loop planted with
$E_0=-m$.
\item Yet $\LP=-m$ for every such formula, satisfiable or not, since $x\equiv\frac23$ lies in $\MET$. On the Fano
plane, for example, $\LP=-7$ while $\min H=-3$.
\end{itemize}
Hence deciding whether an instance is planted is NP-hard, and so is finding a planted ground state, by the
promise-search argument of Corollary~\ref{cor:search}. This is the frustrated-loop form of the observation that finding an agreeing assignment is NP-hard even when the LP is tight and the MAP assignment is
unique~\cite[Thm.~1.4]{SGJ2011}. It also corrects the footnote in~\cite[Suppl.\ Mat.~F]{PeiDiVentra2022}. On tile
instances the decision is NP-complete as well (Theorem~\ref{thm:tile}), even though $E_0$ is known.
\end{remark}

\paragraph{Other plantings.}
Table~\ref{tab:translation} restates each benchmark family as a TCS object. Equation planting and planted
XORSAT~\cite{Hen2019,Kowalsky2022} are linear systems over $\mathrm{GF}(2)$, solved by Gaussian elimination. In the
Wishart planted ensemble~\cite{Hamze2020} the ground state is a $\pm1$ vector in the null space of a random matrix
with orthogonality planted. This is the planted-hypercube-vector problem, which lattice basis reduction solves in the
noiseless model~\cite{Zadik2022} (see also~\cite[p.~4]{Kunisky2023}). Whether the finite-precision regime of the
benchmark falls inside that guarantee has not been checked. Quiet plantings~\cite{KrzakalaZdeborova2009} carry no local
certificate; for them, hardness is governed by Kesten--Stigum and low-degree thresholds.

\FloatBarrier
\section{Hard witnesses}\label{sec:witness}

\subsection{Degeneracy is necessary}

\begin{proposition}[{exact recovery; cf.~\cite[Thm.~1.2]{SGJ2011}}]\label{prop:recovery}
Take the setting of Proposition~\ref{prop:sa} with zero fields and $K_5$-minor-free pieces. Suppose that, in addition,
the ground-state set $\mathrm{GS}(H_k)$ of every piece satisfies $\mathrm{GS}(H_k)\subseteq\{\pm s^*|_{R_k}\}$ and that $(V,\bigcup_kE_k)$ is connected. Then:
\begin{itemize}
\item the cycle LP has the unique optimum $x=\delta(s^*)$ on $\bigcup_kE_k$;
\item $\mathrm{supp}(W)$ is connected;
\item propagating the cut given by this optimum along a spanning tree of $\mathrm{supp}(W)$ returns $\pm s^*$.
\end{itemize}
\end{proposition}

\begin{proof}
At an optimum, each restriction $x|_{E_k}$ is a convex combination of minimizing cuts of the piece. By uniqueness these
equal $\delta(s^*)|_{E_k}$.

Suppose $\mathrm{supp}(W)$ were disconnected. Flipping one of its components $S$ would preserve $H$. Since $\bigcup E_k$
is connected, some edge of a piece crosses $S$, so the flipped state would violate that piece's uniqueness. This is
impossible, because the ground states of a planted instance are exactly the states minimizing every piece.
\end{proof}

So a locally planted instance on which the relaxation fails to return $s^*$ must have degenerate pieces. Hamze et
al.'s class $\F{21}$, whose cells have a unique ground-state pair, gives trivial instances. Hardness in their
experiments grows with the mean cell degeneracy~\cite[Fig.~8(b)]{Hamze2018}. The rest of this section shows that the
room left by degeneracy is real, on their benchmark itself.

\subsection{Tile planting}\label{sec:tiles}

\paragraph{The construction.}
Let $T_L$ be the $L\times L\times L$ torus, with $L$ even and $L\ge4$, and $N=L^3$ spins.
\begin{itemize}
\item A \emph{cell} is a unit cube whose lower corner $u$ has $u_1\equiv u_2\equiv u_3\pmod2$.
\item Cells are edge-disjoint and cover every edge, and every vertex lies in exactly two
cells~\cite[Sec.~III]{Hamze2018}.
\item Two cells share a vertex if and only if they differ by a vector in $\{\pm1\}^3$; then they share exactly that
vertex. So the cell adjacency graph is the body-centred cubic lattice.
\item Each cell $C$ carries an arbitrary $\pm1$ Hamiltonian $H_C$ on its twelve edges, and $H=\sum_CH_C$.
\item Let $\Gamma_C\subseteq\{\pm1\}^8$ be the set of minimizers of $H_C$ on the cell's corners.
\end{itemize}

\begin{definition}[\TILE]
Given even $L\ge4$ and $W\in\{\pm1\}^{E(T_L)}$, decide whether some $s$ has $s|_C\in\Gamma_C$ for every cell, that
is, whether the instance is \emph{planted}.
\end{definition}

When it is planted, the ground states are exactly these $s$, with energy $E_0=E_{\mathrm{cell}}=\sum_C\min H_C$.

\paragraph{The classes.}
Following~\cite[Sec.~III, Fig.~2]{Hamze2018}, cells are classed by their frustrated faces. $\F0$ has none, and $\F6$
has all six. For two frustrated faces, $\F{21}$ and $\F{22}$ distinguish adjacent from opposite faces. For four,
$\F{41}$ and $\F{42}$ distinguish whether the two unfrustrated faces are adjacent or opposite. Write cell states as bits, $\sigma_v=1$ if and only if $s_v=-1$, and let $\1$ be the
all-ones bit vector, the global flip. In a gauge with $0\in\Gamma_C$:
\begin{itemize}
\item $\F0$ and $\F{21}$ are \emph{rigid}, with $\Gamma_C=\{0,\1\}$.
\item $\F{41}$ is a \emph{domino hinge}: $\Gamma_C=\{0,\1,\1_D,\1_{D^c}\}$ for a fixed pair $D$ of adjacent
corners (a domino).
\item $\F{42}$ is a \emph{face hinge}: the same, with a face in place of the domino.
\item $\F{22}$ has four ground-state pairs, constant on four parallel columns.
\item $\F6$ has eight ground-state pairs.
\end{itemize}
These sets are computed from the minimum $T$-joins of the dual octahedron (Lemma~\ref{lem:cells}). Ground-state
counts up to global flip are $1,1,4,2,2,8$ for $\F0,\F{21},\F{22},\F{41},\F{42},\F6$, matching~\cite[Fig.~2]{Hamze2018}.

\begin{theorem}[\TILE{} is NP-complete]\label{thm:tile}
There is a polynomial-time map from NAE-3SAT formulas $\varphi$ with $m$ clauses, each on three distinct variables, to
\TILE{} instances with the following properties:
\begin{enumerate}
\item every cell lies in $\F{21}\cup\F{22}\cup\F{41}\cup\F{42}$;
\item the instance is planted if and only if $\varphi$ is NAE-satisfiable;
\item an NAE-satisfying assignment of $\varphi$ can be read off any ground state of a planted output in time $O(N)$.
\end{enumerate}
\TILE{} is in NP, so it is NP-complete. The elementary layout has $L=O(m)$; the layout of Appendix~\ref{app:layoutB}
has $L=O(\sqrt m)$.
\end{theorem}

\begin{corollary}[promise search]\label{cor:search}
Suppose a polynomial-time algorithm outputs a ground state of every planted \TILE{} instance whose cells lie in
$\F{21}\cup\F{22}\cup\F{41}\cup\F{42}$. Then P${}={}$NP. This holds although:
\begin{itemize}
\item $E_0=E_{\mathrm{cell}}$ is computable in time $O(N)$;
\item the cycle LP satisfies $\LP(W)\ge E_{\mathrm{cell}}$ for every instance, with equality on planted ones
(Proposition~\ref{prop:tile-lp}).
\end{itemize}
\end{corollary}

\begin{proof}
Run the algorithm for its time bound and accept if and only if its output puts every cell at a local minimum. A
planted input makes the algorithm succeed; an unplanted input has no such state. This decides \TILE.
\end{proof}

\begin{theorem}[ETH-tight complexity]\label{thm:eth}
Let $N=L^3$ be the number of spins.
\begin{enumerate}
\item[(a)] Under ETH, no algorithm decides \TILE{} in time $2^{o(N^{2/3})}$.
\item[(b)] Under ETH, no algorithm finds a ground state of every planted instance in time $2^{o(N^{2/3})}$.
\item[(c)] Unconditionally, \TILE{} is decided, and a ground state of a planted instance found, in time
$2^{O(N^{2/3})}$.
\end{enumerate}
In (a) and (b) the time bounds are monotone and time-constructible.
\end{theorem}

The lower bound composes the following steps:
\begin{itemize}
\item the sparsification lemma of Impagliazzo, Paturi and Zane, as used in~\cite[Prop.~23]{deBerg2018};
\item a linear-size reduction from 3-SAT to NAE-3SAT (Appendix~\ref{app:eth});
\item the layout of Theorem~\ref{thm:tile} built on the Cube Wiring Theorem of de Berg et al.~\cite[Thm.~25]{deBerg2018}.
\end{itemize}
The layout puts an $m$-clause formula into $N=O(m^{3/2})$ spins. The upper bound is a transfer matrix over $z$-planes.
So, under ETH, the cost of witness search for tile-planted instances is that of a two-dimensional boundary, as for
three-dimensional spin-glass ground states in general.
\begin{corollary}[frustrated loops on the full torus]\label{cor:loops}
Gauged to any of their ground states, the planted outputs of Theorem~\ref{thm:tile} lie in the loop cone $K(T_L)$, and they
have $\pm1$ couplings on every edge. So the promise-search problem for frustrated-loop planted $\pm1$ instances on the
full cubic torus is NP-hard. Under ETH it has no algorithm running in time $2^{o(N^{2/3})}$; but see Remark~\ref{rem:eth}.
\end{corollary}

\begin{proof}
Each cell, in the planted gauge, lies in $P(Q_3)=K(Q_3)$ (Corollary~\ref{cor:tile-in-loop}). Cells are edge-disjoint,
so their atoms sum to an element of $K(T_L)$.
\end{proof}

The hard instances are therefore Hen-type instances~\cite{Hen2015} in the planted gauge, with no heavy weights and no
dilution. The price is the promise: membership in $K$ holds only up to an unknown gauge, and that gauge is the planted
state.

\begin{theorem}[degeneracy dichotomy]\label{thm:dichotomy}
The following hold.
\begin{enumerate}
\item If every cell has at most two ground-state pairs, then each $\Gamma_C$ is an affine subspace of
$\mathrm{GF}(2)^8$. Then \TILE{} is a linear system over $\mathrm{GF}(2)$ and is solved, with a witness, in
polynomial time. This covers the classes $\F0$, $\F{21}$, $\F{41}$ and $\F{42}$.
\item With the four-pair class $\F{22}$ allowed in addition, \TILE{} is NP-complete (Theorem~\ref{thm:tile}).
\end{enumerate}
\end{theorem}

\begin{proof}
For part~1, a pair $\{g,g\oplus\1\}$ is the coset $g+\mathrm{span}\{\1\}$. Two pairs $\{g,g\oplus\1,h,h\oplus\1\}$
form the coset $g+\mathrm{span}\{\1,g\oplus h\}$. The conjunction of affine constraints is a linear system, solved by Gaussian
elimination. That $\F{22}$ is not affine follows from its column relation (Lemma~\ref{lem:clause}): $0$ and the two
states $\1_{K_{00}}$ and $\1_{K_{10}}$, each flipping a single column, lie in $\Gamma_C$, but their sum does not.
\end{proof}

\paragraph{Reading.}
Hamze et al.\ observed that hardness grows with the mean cell degeneracy $\mathbb E|\Gamma|$ across mixtures of $\F6$
with $\F{22}$ or $\F{42}$~\cite[Figs.~8--10]{Hamze2018}. Theorem~\ref{thm:dichotomy} is the worst-case statement behind
that trend. With cells of at most two pairs every instance is easy. One class of four pairs suffices for
NP-completeness, and so does the eight-pair class $\F6$ together with $\F{42}$, the benchmark's own mixture:

\begin{theorem}[the benchmarked class]\label{thm:g46}
\TILE{} remains NP-complete when every cell lies in $\F6\cup\F{42}$, the classes of Hamze et al.'s benchmarked
ensemble \texttt{gallus\_46}~\cite[Fig.~7]{Hamze2018}. The reduction from NAE-3SAT has $L=O(m)$; its planted
outputs lie in the support of that ensemble; and a NAE-satisfying assignment is read off any ground state in time
$O(N)$.
\end{theorem}

So finding a ground state is NP-hard on the support of \texttt{gallus\_46} as well, by the argument of
Corollary~\ref{cor:search}. The proof is in Appendix~\ref{app:g46}. Without a rigid class the background is made of
$\F{42}$ face hinges, whose locked faces glue into one connected plate structure, and wires are $\F6$ cells that
become domino hinges only once enough of their corners are anchored to it. The new ingredient is a global anchoring
lemma: a monotonicity argument reduces it to four finite worst-case windows, which are machine-checked. The
ETH-tight bound for this class needs the $L=O(\sqrt m)$ layout and is open (Section~\ref{sec:discussion}).

\begin{remark}[if ETH fails]\label{rem:eth}
Parts (a) and (b) of Theorem~\ref{thm:eth} assume ETH. The preprint~\cite{OpenAI2026ETH} claims, for every fixed $k$ and $D$, a
deterministic algorithm that counts the satisfying assignments of a $k$-CNF formula with $n$ variables and at most
$Dn$ clauses in time $2^{O(n/\sqrt{\log n})}$. That would refute ETH, and (a) and (b) would then be vacuous. The
reduction itself is fine-grained: by the second and third steps of the lower-bound argument after Theorem~\ref{thm:eth}, 3-SAT with $n$ variables and $O(n)$ clauses
becomes, in polynomial time, a \TILE{} instance with $N=O(n^{3/2})$ spins. So weaker exponential lower bounds still
transfer. For example, if 3-SAT with $O(n)$ clauses has no algorithm running in time $2^{n/(\log n)^a}$ for some
$a>\frac12$, which is consistent with the claimed algorithm, then \TILE{} has no algorithm running in time
$2^{cN^{2/3}/(\log N)^a}$ for some constant $c>0$, and part (c) of that theorem is tight up to a factor $(\log N)^a$ in the
exponent. Part (c), and every result outside that theorem and the last sentence of Corollary~\ref{cor:loops}, is
independent of ETH.
\end{remark}

\subsection{Proof overview of Theorem~\ref{thm:tile}}

The reduction encodes every variable of $\varphi$ as a \emph{network}: a closed loop of linked cells forced to a
single bit. The full argument is in Appendix~\ref{app:reduction}; here are the four ingredients.

\paragraph{Cells.}
By $T$-join duality on the dual octahedron (Lemma~\ref{lem:cells}):
\begin{itemize}
\item rigid cells serve as background;
\item $\F{41}$ cells carry a wire through two corners forming a domino;
\item $\F{42}$ cells fan a wire out across a face;
\item one $\F{22}$ cell implements a clause. Projecting out one of its four columns leaves exactly the
not-all-equal relation on the other three, up to negations set by a local gauge (Lemma~\ref{lem:clause}).
\end{itemize}

\paragraph{Networks.}
A \emph{linked instance} labels shared corners by networks. Two conditions make it work:
\begin{itemize}
\item \emph{well-typed}: every cell is background, a wire, a fan-out or a clause, with the corresponding $\Gamma_C$;
\item every network graph is connected.
\end{itemize}
For a well-typed instance with connected networks, planted states correspond exactly to network bits satisfying all
clause relations (Lemma~\ref{lem:network}). Contacts between unlinked cells are harmless, and no background
connectivity is needed.

\paragraph{Wires and chirality.}
The two link corners of a wire cell form a domino if and only if consecutive steps $a,a'\in\{\pm1\}^3$ satisfy
$a\cdot a'=-1$. Such steps differ in two coordinates, so the sign product $a_xa_ya_z$ is constant along a wire
(Lemma~\ref{lem:chirality}). Wires therefore have an orientation, and fan-out ports a polarity. Every loop edge, the wire joining consecutive occurrences of a variable, must join ports of
opposite polarity. A first, unoriented router failed on random formulas for exactly this reason
(Appendix~\ref{app:verification}).

\paragraph{Layout.}
Space is cut into blocks of side $8$, with $128$ cells each. All thirty oriented block templates, one for each ordered pair of faces,
exist and are machine-checked (Lemma~\ref{lem:templates}), as is one 195-cell clause-cluster template. Clause clusters sit
in a planar array, and loop edges are routed above them at distinct heights (layout~A), or by Cube Wiring
for $L=O(\sqrt m)$ (layout~B).

The proof layout was checked end to end. Instances from layout~A, built from formulas including unsatisfiable and
random ones, were decided by exact solvers that do not use the gadget theory: the construction's own verifier and an
independently written decider. Both confirmed ``planted $\Leftrightarrow$ NAE-satisfiable''
(Appendix~\ref{app:verification}).

\section{The dual problem: how frustrated can a planted instance be?}\label{sec:frustration}

For a weighted signing $W_e=\sigma_ew_e$ with $w>0$ and $\sigma_e\in\{\pm1\}$, the \emph{frustration} is
\[
f(W)=\frac{\min_sU_W(s)}{\sum_e|W_e|},\qquad U_W(s)=\sum_e|W_e|\,[\,W_es_is_j<0\,],
\]
the least unsatisfied weight as a fraction of the total. For $\pm1$ signings, $\min_sU_W$ is the frustration index;
$F_{\max}(G)$ denotes its maximum over signings. If $W\in P(G)$, then $f(W)=\mathrm{neg}(W)/|W|=\frac12-\sum_eW_e/(2|W|)$.

\begin{proposition}[the loop cap]\label{prop:loopcap}
Let $G$ have girth $g$. Every nonzero $W\in K(G)$ has $f(W)\le1/g$.
\end{proposition}

\begin{proof}
Write $W=\sum_kc_kl_{C_k,f_k}+p$ with $c,p\ge0$. Then $\sum_eW_e=\sum_kc_k(|C_k|-2)+\sum_ep_e$ and
$|W|\le\sum_kc_k|C_k|+\sum_ep_e$. So $\sum W/|W|\ge\min\{(g-2)/g,1\}$.
\end{proof}

Hence frustration above $1/g$ certifies that an instance is not frustrated-loop planted. On graphs without a $K_5$
minor the cap is the true maximum.

\begin{proposition}[{cf.~\cite{Schrijver2002,ChenLiWang2026,HuLiWang2026}}]\label{prop:girth}
If $G$ has no $K_5$ minor, girth $g$ and bridge set $B$, then every weighted signing has
$\min_sU_W(s)\le\sum_{e\notin B}|W_e|/g$. In particular $F_{\max}(G)\le\lfloor(|E|-|B|)/g\rfloor$.
\end{proposition}

\begin{proof}
Write $U$ as a linear function of the cut vector $x$. Define $\hat x$ by:
\begin{itemize}
\item on bridges, $\hat x_e\in\{0,1\}$, chosen to satisfy the bridge;
\item on other edges, $\hat x_e=1/g$ if $\sigma_e=+$ and $1-1/g$ if $\sigma_e=-$.
\end{itemize}
Every cycle inequality reads $\sum_{F}(1-x_e)+\sum_{C\setminus F}x_e\ge1$. Each summand at $\hat x$ is at least $1/g$
and $|C|\ge g$, so $\hat x\in\MET(G)$. Then $U(\hat x)=\sum_{e\notin B}|W_e|/g$, and $\MET(G)$ is the cut
polytope~\cite[Cor.~3.10]{BarahonaMahjoub1986}.
\end{proof}

The planar $\pm1$ case is Theorem~1.6 of Chen, Li and Wang~\cite{ChenLiWang2026}, proved by $T$-joins in the dual.

The same feasible point also gives the bound for every signed graph without an odd-$K_5$ minor. Such signed graphs are
weakly bipartite by Guenin's theorem, see~\cite[p.~256]{Schrijver2002}, so the polyhedron of odd-circuit covers is
integral. The all-negative case is~\cite[Lemma~1, Prop.~3]{HuLiWang2026}.

The bound is tight for the non-planar $K_{3,4}$, with $F_{\max}=3$. The hypothesis cannot be dropped:
$F_{\max}(K_{4,8})=10>\lfloor32/4\rfloor$~\cite[Thm.~27]{Bowlin2012}.

\begin{proposition}[maximum frustration lives on a facet]\label{prop:facet}
The supremum of $f$ over weighted signings of $G$ equals $\max_rf(r)$, over the facet normals $r$ of $\CUT(G)$. It is
attained when $r$ has full support, and is otherwise approached by $r+\varepsilon\1$.
\end{proposition}

\begin{proof}
Gauge $W$ into $P(G)=\CUT(G)^*$. The cut cone is full-dimensional and pointed, so $P(G)$ is generated by its extreme
rays, which are the facet normals $r_i$. Write $W=\sum c_ir_i$ with $c\ge0$.

Each nonzero $r\in P(G)$ has $\sum r>0$. Indeed $H_r(\1)=-\sum r$ is at most the average of $H_r$, which is $0$, with
equality only if $r=0$. By the mediant inequality,
\[
\frac{\sum W}{|W|}\ge\frac{\sum_ic_i\sum r_i}{\sum_ic_i|r_i|}\ge\min_i\frac{\sum r_i}{|r_i|},
\]
so $f(W)\le\max_if(r_i)$. Finally $\1\in P(G)$ and $f$ is continuous, which gives the approximation.
\end{proof}

\begin{figure}[!tb]
\centering
\includegraphics[width=0.92\textwidth]{figures/max-frustration-landscape.png}
\caption{Maximum frustration across graph families: the least unsatisfied weight as a fraction of the total,
maximized over signings (weighted in panel (a), $\pm1$ in panels (b)--(d)). (a) $K_5$-minor-free graphs of girth $g$,
maximum $1/g$ (Proposition~\ref{prop:girth}). (b) $K_{l,r}$ with $r$ a multiple of $2^{l-1}$: the Graham--Sloane
bound, shown sharp by Bowlin~\cite{Bowlin2012}. (c) $K_n$: Petersdorf's value~\cite{GadouleauZeng2026}. (d) $\Z^d$:
hollow points are the lower bounds $\max(\frac14,\frac12-\frac1{2\sqrt d})$ from the fully frustrated
lattice~\cite{Derrida1979,Derrida1980}; the maximum is known only for $d=2$. Filled points are exact values. Dashed
lines mark the loop cap $1/g$ of the shortest cycle and the trivial bound $\frac12$.}
\label{fig:landscape}
\end{figure}

\begin{example}[weighted versus $\pm1$]\label{ex:k44}
Some exact values:
\begin{itemize}
\item On $K_5$ the maximizer is the pentagonal facet, the gauged all-negative $K_5$, with $f=\frac25$. This is
Petersdorf's $\lfloor(n-1)^2/4\rfloor/\binom n2$ at $n=5$~\cite[Thm.~4]{GadouleauZeng2026}.
\item On $K_{4,4}$ the $\pm1$ maximum is $F_{\max}/|E|=\frac14$. The weighted supremum is $\frac7{24}$, attained by
the facet normal
\[
\begin{pmatrix}-1&2&2&1\\2&1&-1&2\\2&-1&2&-1\\-1&-2&1&2\end{pmatrix},
\]
with minimum unsatisfied weight 7 out of 24. This was checked by enumerating the $2^8$ states.
\item On $K_{4,8}$, Bowlin's extremal signing~\cite{Bowlin2012} is an extreme ray of $P(K_{4,8})$, with
$f=\frac5{16}$.
\end{itemize}
\end{example}

\paragraph{Lattices.}
\begin{itemize}
\item On $\Z^2$, planar of girth 4, the maximum is $\frac14$. It is attained by the fully frustrated lattice.
\item On the cubic torus with even $L$, the edge set
\[
\begin{aligned}
X={}&\{x\text{-edges at }(y,z)\equiv(0,0)\}\cup\{y\text{-edges at }(x,z)\equiv(0,1)\}\\
&\cup\{z\text{-edges at }(x,y)\equiv(1,1)\}
\end{aligned}
\]
(coordinates mod 2) meets every plaquette exactly once. So the fully frustrated simple-cubic lattice has frustration exactly
$\frac14$, and its ground-state energy per spin is $-\frac32$. It is also a frustrated-plaquette planted instance,
$H=\frac14\sum_pH_p$. This is the configuration of Derrida, Pomeau, Toulouse and
Vannimenus~\cite[p.~619]{Derrida1979}.
\item They also show that for $d>4$ no such configuration exists (``overblocking'')~\cite{Derrida1979}, and bound
$E_d\ge-\sqrt d$ through the largest eigenvalue $2\sqrt d$~\cite{Derrida1980}. So fully frustrated hypercubic
lattices with $d\ge5$ exceed the loop cap $\frac14$ and are not frustrated-loop planted.
\item Whether any signing of $\Z^3$ exceeds $\frac14$ is open: Proposition~\ref{prop:girth} does not apply, since
$\Z^3$ has $K_5$ minors.
\end{itemize}
Figure~\ref{fig:landscape} summarizes these values.

\FloatBarrier
\section{Average case, recommendations and open problems}\label{sec:discussion}

\paragraph{Average case.}
Every hardness statement above is worst case. For the random ensembles actually used---random loops at a given
density, or random cells drawn from a class mixture---typical-case complexity is open. Small exploratory runs
suggest where the question bites:
\begin{itemize}
\item On the $4^3$ torus, the cycle LP returned an integral ground state on all 32 randomly gauged frustrated-loop
instances we tried. These covered loop densities from $0.1$ to $2$.
\item On one all-$\F6$ tile instance at $L=6$, the LP value equalled $E_0$, but 451 of the 648 coordinates of the
optimal vertex were fractional.
\end{itemize}
These are small exploratory runs, not evidence of a trend. They suggest that loop benchmarks may often be solved
by the relaxation outright, whereas degenerate tile benchmarks leave a fractional optimal face. A typical-case
theorem in either direction would be the natural next result.

\paragraph{Recommendations for benchmark design.}
\begin{enumerate}
\item \emph{Report the certificate type.} State which relaxation is tight at the planted state, and whether its
optimal vertex is integral. This is cheap, and it separates ``hard for heuristic~X'' from ``hard for polynomial
algorithms''.
\item \emph{Treat local degeneracy as the knob.} With $K_5$-minor-free pieces that each have a unique ground-state pair, the
relaxation recovers $\pm s^*$ (Proposition~\ref{prop:recovery}). With cells of at most two ground-state pairs \TILE{} is a linear system
(Theorem~\ref{thm:dichotomy}). For tile planting, hardness requires degenerate, non-affine cells.
\item \emph{To escape the cycle relaxation, plant with non-cycle facets.} Frustration above $1/g$ is impossible for
loop planting (Proposition~\ref{prop:loopcap}). Tiles built from non-cycle facets of the cut polytope, for example
the pentagonal lift of Example~\ref{ex:rbm} on $K_{4,4}$ cells, are the extreme rays the loop cone misses. Bounded
pieces are still certified at Sherali--Adams level $t+1$, so escaping every bounded level requires growing
treewidth, where algebraic attacks become relevant.
\item \emph{For hardness beyond local certificates, use quiet or cryptographic planting,} whose hardness rests on
conjectures. Local planting gives away tightness by construction.
\end{enumerate}

\paragraph{Open problems.}
\begin{enumerate}
\item Does the ETH-tight bound of Theorem~\ref{thm:eth} hold for \texttt{gallus\_46}? The remaining obligation is a
$L=O(\sqrt m)$ layout that keeps the clause regions in one slab, uses only socket templates among the templates that
face the slab from the next layer, and keeps a margin of one block (Appendix~\ref{app:g46}). Is \TILE{} restricted to
$\F6\cup\F{22}$ (\texttt{gallus\_26}) NP-complete? There no rigid or face-locked class is available for the
background.
\item If ETH fails, as claimed in~\cite{OpenAI2026ETH}, is $2^{N^{2/3-o(1)}}$ still the time complexity of \TILE{}?
\item Typical-case LP integrality for random frustrated loops and random tile mixtures, as the system size grows.
\item Is the maximum frustration of $\Z^3$ equal to $\frac14$?
\item Does the lattice-reduction attack on the Wishart planted ensemble survive the ensemble's finite precision?
\end{enumerate}

\section*{Data availability}
No new data were created or analysed in this study. The code that performs the computational checks of
Appendix~\ref{app:verification} is available at \url{https://github.com/PeaBrane/what-planting-gives-away}, commit
\texttt{ff3b3b8}, and is archived at \href{https://doi.org/10.5281/zenodo.24042594}{doi:10.5281/zenodo.24042594},
under the MIT licence.

\appendix
\section{The reduction in detail}\label{app:reduction}

Write states as bits, $\sigma_v=1$ if and only if $s_v=-1$. Corners of a cell $u$ are $u+d$ with
$d\in\{0,1\}^3$; the \emph{direction} of a corner is $a=2d-\1\in\{\pm1\}^3$. The other cell through that vertex is
$u+a$, in which the vertex has direction $-a$.

\subsection{Cells}

\begin{lemma}[$T$-join duality]\label{lem:cells}
Let $A$ be the antiferromagnetic edges of a cube coupling, and $T$ its frustrated faces, read as vertices of the
dual octahedron $O$. The map $\sigma\mapsto U(\sigma)$, sending a state to its set of unsatisfied edges, sends
$\Gamma_C$ two-to-one onto the minimum $T$-joins of $O$. Moreover $H_C=-12+2|U|$.
\end{lemma}

\begin{proof}
$U(\sigma)=A\triangle\delta(S)$, where $S=\{\sigma=1\}$. The cube is planar, so the duals of its cuts are the even subgraphs of $O$. Hence $\{U(\sigma)^*\}$ is the set of $T$-joins of $O$. The map is two-to-one because $\delta(S)=\delta(S^c)$.
\end{proof}

This gives the class table of Section~\ref{sec:witness}:
\begin{itemize}
\item $\F0$: $T=\emptyset$, so the minimum join is empty and unique.
\item $\F6$: $T$ is all six vertices of $O$, and the minimum $T$-joins are the eight perfect matchings of $O$.
\item $\F{21}$: $T$ is a dual edge, so the minimum join is unique.
\item $\F{41}$ (frustrated faces $x_0,y_0,z_0,z_1$): the two minimum joins are the matchings $\{x_0z_0,y_0z_1\}$ and
$\{x_0z_1,y_0z_0\}$. They differ by $\delta(D)$ for the domino $D=x_0\cap y_0$.
\item $\F{42}$ ($T$ a 4-cycle of $O$): the two perfect matchings of the cycle differ by the cut of a face.
\item $\F{22}$ ($T=\{z_0,z_1\}$, opposite): the four paths $z_0fz_1$.
\end{itemize}
The cube group acts transitively on dominoes and on faces and preserves classes, so every domino and every face
occurs. All 4096 couplings were enumerated to confirm the table (Appendix~\ref{app:verification}).

\begin{lemma}[clause cell]\label{lem:clause}
Let $W_0$ be the $\F{22}$ cell with antiferromagnetic edges $(000,100)$ and $(001,101)$. Let $K_{ab}=\{(a,b,0),(a,b,1)\}$
be its four vertical columns, with column bits $t=(t_{00},t_{10},t_{11},t_{01})$.
\begin{enumerate}
\item Every $\sigma\in\Gamma(W_0)$ is constant on columns, and $\Gamma(W_0)=\{0000,1000,0100,1001\}$ together with
their complements.
\item $\exists t_{00}:\ t\in\Gamma(W_0)$ if and only if $\NAE(t_{10},\lnot t_{11},t_{01})$.
\item For each sign pattern $\varepsilon\in\{0,1\}^3$, a local gauge of $W_0$ by whole columns gives an $\F{22}$ cell
$W_\varepsilon$ with $\exists t_{00}:\ t\in\Gamma(W_\varepsilon)$ if and only if
$\NAE(t_{10}\oplus\varepsilon_1,t_{11}\oplus\varepsilon_2,t_{01}\oplus\varepsilon_3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The four minimum $T$-joins correspond to the flips $\emptyset$, $K_{00}$, $K_{10}$ and $K_{00}\cup K_{01}$. Projecting
out $t_{00}$ leaves $\{000,100,001,111,011,110\}$, which misses exactly $010$ and $101$. A gauge by $\1_K$ on a column
maps $\Gamma$ to $\Gamma\oplus\1_K$ and preserves face frustrations; choose the columns by~$\varepsilon$.
\end{proof}

\subsection{Networks}

A \emph{link} is a pair of cells $\{C,C+a\}$, $a\in\{\pm1\}^3$, labelled by a network $x$. Its vertex is the shared
corner. A \emph{linked instance} has at most one link per vertex. Vertices not in a link are \emph{unlabelled}, and $C_x$
denotes the corners of $C$ labelled $x$. The instance is \emph{well-typed} if every cell is one of the following:
\begin{itemize}
\item \emph{background}: no labelled corner, and $\Gamma_C=\{0,\1\}$;
\item \emph{wire}: one label, $C_x=D$ a domino, and $\Gamma_C=\{0,\1_D,\1_{D^c},\1\}$;
\item \emph{fan-out}: one label, $C_x=F$ a face, and $\Gamma_C=\{0,\1_F,\1_{F^c},\1\}$;
\item \emph{clause}: four columns with four distinct labels, $\Gamma_C$ constant on columns with column relation
$R_C$.
\end{itemize}
The network graph $G_x$ joins vertices that are labelled $x$ and lie in $C_x$ for a common wire or fan-out cell, or
that form a column of a clause cell.

\begin{lemma}[network lemma]\label{lem:network}
If a linked instance is well-typed and every $G_x$ is connected, it is planted if and only if some
$\beta:\{\text{networks}\}\to\{0,1\}$ satisfies $(\beta(x_1),\dots,\beta(x_4))\in R_C$ for every clause cell.
\end{lemma}

\begin{proof}
($\Leftarrow$) Set $\sigma=0$ on unlabelled vertices and $\sigma=\beta(x)$ on vertices labelled $x$.

($\Rightarrow$) Every state in $\Gamma_C$ of a wire or fan-out is constant on $C_x$, and every clause state is constant on
columns. So $\sigma$ is constant along the edges of $G_x$, and hence on each network.
\end{proof}

Given $\varphi$, the construction uses one network per variable and one private network $p_j$ per clause $c_j$. The
clause cell $C_j$ carries $p_j$ on column $K_{00}$ and the three variables on the other columns, with
$W_{\varepsilon(j)}$ set by the clause's negations. Eliminating each $p_j$ by Lemma~\ref{lem:clause} shows: the
instance is planted if and only if $\varphi$ is NAE-satisfiable, and $x_i=\sigma_v$ for any vertex $v$ labelled $x_i$.

\subsection{Geometry}

A \emph{wire} is a sequence of cells $c_0,\dots,c_r$ with steps $a_t=c_{t+1}-c_t\in\{\pm1\}^3$, linked consecutively.

\begin{lemma}[domino rule and chirality]\label{lem:chirality}
The two link corners of $c_t$ form a domino if and only if $a_{t-1}\cdot a_t=-1$. Along a wire, the sign product
$\pi(a)=a_xa_ya_z$ is therefore constant.
\end{lemma}

\begin{proof}
Corners with directions $b,b'$ are adjacent if and only if $b\cdot b'=1$. Apply this to $b=-a_{t-1}$ and $b'=a_t$.
Vectors with $a\cdot a'=-1$ differ in two coordinates, so they have the same sign product.
\end{proof}

Hence an oriented wire uses steps from one tetrahedron,
\[\Delta_+=\{(1,1,1),(1,-1,-1),(-1,1,-1),(-1,-1,1)\}\quad\text{or}\quad \Delta_-=-\Delta_+,\] and fan-out ports carry a polarity $\pi$. The two
outward ports of a fan-out have opposite polarities, and a loop edge must join a $+$ port to a $-$ port.

Fix the block side $S=8$; coarse vertex $g\in\Z^3$ owns the cells $u$ with $u-Sg\in[-4,4)^3$. For a travel
direction, a \emph{canonical crossing wire} alternates between the two $\Delta_+$ steps with that coordinate.

\begin{lemma}[templates]\label{lem:templates}
For each of the 30 ordered pairs of distinct block faces there is a $\Delta_+$ wire inside a block. It enters through the
first face along the canonical crossing wire and leaves through the second, and the domino rule holds at every cell,
including across faces.

There is a 195-cell clause-cluster template in a $6\times4\times2$-block region. Its six port wires end at the $+z$
faces of designated socket blocks, with polarities alternating as required.
\end{lemma}

Both are finite objects. They were found by search and verified cell by cell (Appendix~\ref{app:verification}).
Consecutive blocks on a coarse path glue along the shared canonical wire, because blocks are translates by multiples
of $S\equiv0\pmod4$.

\paragraph{Layout A.}
\begin{itemize}
\item Clause clusters sit at $O_j=(6(j\bmod q),4\lfloor j/q\rfloor,0)$, with $q=\lceil\sqrt m\rceil$.
\item The occurrences of each variable are joined cyclically by loop edges, from a $+$ port to the next occurrence's
$-$ port.
\item Loop edge $e$ rises from its socket column, follows a plane route at height $h_e\ge2$, and descends. Interior
route points have an odd coordinate.
\end{itemize}
Edges at a common height have disjoint routes; $h_e=2+e$ always works. Expanding each coarse vertex by its template
gives a well-typed linked instance with connected networks:
\begin{itemize}
\item cells are distinct because blocks and cluster regions are disjoint;
\item link shapes are correct by the domino rule;
\item each variable's network is a closed loop through its fan-outs.
\end{itemize}
The coarse extents are $O(\sqrt m)$ horizontally and $O(m)$ vertically, so $L=O(m)$, and the construction is
explicit and polynomial. This proves Theorem~\ref{thm:tile}.

\subsection{Layout B and the ETH bound}\label{app:layoutB}\label{app:eth}

\paragraph{Layout B.}
\begin{itemize}
\item Place the clause clusters in a $q\times q$ array with $q=\lceil\sqrt m\rceil+1$. Translate the base by $(2,2)$ to fit
the 1-based box of~\cite{deBerg2018}; this preserves 2-spacing and even residues.
\item Let $\Sigma$ be the $6m$ sockets, and $Q$ a set of $3m$ disjoint pairs $\{q_e,q_e+2e_x\}$ with even coordinates.
\item The Cube Wiring Theorem~\cite[Thm.~25]{deBerg2018} wires the matching (the $+$ socket of $e$ to $q_e$, the $-$
socket to $q_e+2e_x$) by vertex-disjoint paths in a box of height $O(q)$. Its proof is constructive.
\item A cap of three coarse vertices joins $q_e$ to $q_e+2e_x$ above the box.
\end{itemize}
Every coarse block on a path is then entered and left through two distinct faces, so its template exists. So $L=O(\sqrt m)$ and $N=O(m^{3/2})$.

\paragraph{From 3-SAT to NAE-3SAT, at linear size.}
Eliminate unit clauses by unit propagation, delete tautological clauses, and add a global variable $w$.
\begin{itemize}
\item Replace $(\ell_1\vee\ell_2)$ by $\NAE(\ell_1,\ell_2,w)$.
\item Replace $(\ell_1\vee\ell_2\vee\ell_3)$ by $\NAE(\ell_1,\ell_2,y_c)\wedge\NAE(\lnot y_c,\ell_3,w)$, with a fresh
$y_c$. This uses $\NAE(a,b,c,w)\iff\exists y:\ \NAE(a,b,y)\wedge\NAE(\lnot y,c,w)$.
\end{itemize}
By complement symmetry we may take $w=0$. The result has $O(n)$ variables and clauses.

\paragraph{Lower bound.}
By sparsification, 3-SAT with $O(n)$ clauses has no $2^{o(n)}$ algorithm under ETH. Composing with the two steps above
gives \TILE{} instances with $N=O(n^{3/2})$. So a $2^{o(N^{2/3})}$ algorithm for \TILE{} would give a $2^{o(n)}$
algorithm for sparse 3-SAT. Search reduces to decision as in Corollary~\ref{cor:search}.

\paragraph{Upper bound.}
Every cell spans two consecutive $z$-planes. Enumerate the state of plane $0$ ($2^{L^2}$ choices) and propagate the
set of reachable plane states layer by layer, at cost $2^{2L^2}\mathrm{poly}(L)$ per layer. The total is
$2^{3L^2+O(\log L)}=2^{O(N^{2/3})}$, and back-pointers return a ground state.

\subsection{The benchmarked class \texttt{gallus\_46}}\label{app:g46}

This section proves Theorem~\ref{thm:g46}. Fix the block side $S=12$, so that every block has the same background
phase ($3\mid S$).

\paragraph{Profile.}
\begin{itemize}
\item \emph{Background}: $\F{42}$ cells whose two locked faces, or \emph{plates}, are perpendicular to the axis
$(u_1+u_2+u_3)\bmod3$ of the cell $u$.
\item \emph{Wires}: $\F6$ cells, gauged so that $0,\1_D\in\Gamma_C$ for the link domino $D$.
\item \emph{Fan-outs}: $\F{42}$ face hinges, as in Theorem~\ref{thm:tile}.
\item \emph{Clause}: one $\F6$ cell whose corners are split into the four dominoes $\{01,26,37,45\}$; the domino
$45$ carries a private bit, and for every sign pattern the projection onto the other three is the not-all-equal
relation of the clause's literals.
\end{itemize}
Every $\F6$ coupling used is an image of one representative under the cube group and gauges, and likewise for
$\F{42}$. These orbits are the whole classes. So every planted output lies in the support of
\texttt{gallus\_46}.

\paragraph{Locks and anchoring.}
An $\F{42}$ cell forces its state to be constant on each plate, so its plate corners are joined in the \emph{lock
graph} $\Lambda$ of the $\F{42}$ cells. Unlike a rigid background, a single lock component does not reach a wire
cell's corners. Let $A_0$ be a component of $\Lambda$. Grow $A\supseteq A_0$ by \emph{propagated anchoring}:
whenever a wire cell $C$ with link domino $D$ satisfies $\Gamma_C\cap\{\sigma:\sigma=0\text{ on }C\cap A\}=\{0,\1_D\}$,
add the lock components of its unlabelled corners to $A$.

\begin{lemma}[generalized network lemma]\label{lem:network46}
Suppose every wire cell is eventually added to $A$, fan-outs are $\F{42}$ face hinges, background cells have
$0\in\Gamma_C$, every clause cell is an $\F6$ cell with four dominoes carrying distinct labels, and every network is
connected through wire and fan-out cells. Then the instance is planted if and only if the clause relations are
jointly satisfiable.
\end{lemma}

\begin{proof}
($\Leftarrow$) Set every unlabelled vertex to $0$ and every network vertex to its bit; each wire cell has
$0,\1_D\in\Gamma_C$. ($\Rightarrow$) A planted state is constant on $A_0$; complement it so that it is $0$ there.
Following the order of propagation, each added cell sees $0$ on its anchored corners, so its state is $0$ or $\1_D$,
which forces $0$ on its other unlabelled corners. So every wire is constant on its domino and every fan-out on its
face, the state is constant on each network, and each clause cell imposes its relation.
\end{proof}

Turns of an oriented wire create contacts between cells three steps apart, because three distinct consecutive
$\Delta_+$ steps sum to minus the fourth. A wire cell with too many unanchored contacts cannot be pinned. The
construction therefore uses sparse templates at $S=12$: no template cell lies in an extreme layer of its block except
the crossing cells, and every cell has at most one contact. The clause cluster (264 cells) uses second-level
fan-outs. Both are machine-checked, as is the fact that every $\F6$ cell is pinnable from anchored non-$\F6$
corners.

\paragraph{Layout.}
Layout~A carries over with these templates and the cluster. Its clause regions lie in the slab of blocks with
$z\in\{-1,0\}$, every path block has $z\ge1$, and the only templates at $z=1$ are the socket templates. The instance
is placed on the torus with a margin of at least one block, so that $L=S\,n_b$ with $n_b\ge h_{\max}+4$ blocks per
axis, where $h_{\max}$ is the top path layer.

\paragraph{Global anchoring.}
Call the \emph{foam} of a block its background cells in the extreme layers, minus every possible crossing cell. The
corners of the foam in the two facing shell layers of adjacent blocks $g,g'$ that lie in the periodic giant component
of the foam form the \emph{interface set} $I(g,g')$. It is \emph{robust} if neither block is in the slab and the pair
is not a lateral pair in the layers $z=1$ or $z=-2$ next to the slab.

\begin{lemma}[global anchoring]\label{lem:anchoring}
In every layout-A instance placed with margin at least one, all robust interface sets lie in one component $K$ of
$\Lambda$, and propagated anchoring from $A_0:=K$ adds every wire cell.
\end{lemma}

\begin{proof}
\emph{Monotonicity.} Adding $\F{42}$ cells only merges components of $\Lambda$, and it only enlarges the anchored
set: if $\Gamma_C\cap\{\sigma=0\text{ on }P\}=\{0,\1_D\}$, the same holds for every $P'\supseteq P$ disjoint from $D$.
Propagation is a monotone fixpoint, so its result does not depend on the order.

\emph{Windows.} A window model is a finite set of cells, each absent or carrying the coupling it has in the instance
at the same position modulo $L$. Its lock graph maps homomorphically into the instance's, so by monotonicity
connectivity and pinning derived in the model hold in the instance. The model is consistent because the margin keeps
$n_b\ge h_{\max}+4$. In the \emph{worst-case} models every slab block not explicitly kept is absent. These models do
not depend on the position, the formula or the patch array, so every instance contains each of them. Four
families are machine-checked:
\begin{itemize}
\item[(W1)] for a non-slab block $b$ at each height $z_b\in\{-4,-3,-2,1,2,3\}$, all robust interface sets of $b$ lie
in one component of the window $b+[-2,2]^3$;
\item[(W2)] in a clause region with a two-block margin, propagation from the robust interfaces pins all 257 cluster
$\F6$ cells;
\item[(W3)] each of the 30 templates in a block at $z_b\in\{2,3\}$, with its block interior, is fully pinned in the
window $b+[-2,2]^3$;
\item[(W4)] the region with its six socket templates is fully pinned: 329 $\F6$ cells.
\end{itemize}
Heights not listed contain no slab in their window and are covered by translation and monotonicity. At $z_b=1$,
exactly the 10 templates with a face towards the slab fail (W3), and in layout~A those occur only as socket
templates, covered by (W4).

\emph{Gluing.} The non-slab blocks form a band of layers. By (W1), the robust interfaces of each band block lie in
one component, and consecutive blocks share interfaces, so all robust interface sets lie in one component $K$.
Every window start in (W2)--(W4) then lies in $K$, so every cluster cell and every template cell is pinned, and
these are all the wire cells.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:g46}]
The construction is polynomial, with $L=O(m)$ as in layout~A. The hypotheses of Lemma~\ref{lem:network46} hold by
construction, and the first one holds by Lemma~\ref{lem:anchoring}. The clause relations are the not-all-equal
relations of the clauses, so the instance is planted if and only if the formula is NAE-satisfiable, and an assignment
is read off the network bits.
\end{proof}

\paragraph{The ETH-tight version.}
Layout~B would give $L=O(\sqrt m)$. The window argument needs three facts about it: (i) clause regions lie only in
$z\in\{-1,0\}$; (ii) every template at $z=1$ with a face towards the slab is a socket template; (iii) the margin is at
least one block. Windows at $z=1$ pass for all 20 templates without a face towards the slab and for all 30 socket
template shapes. Layout~B for this class is not implemented, so the ETH-tight bound for \texttt{gallus\_46} is
left open.

\section{Computational checks}\label{app:verification}

The proofs above are by hand except where a finite object is checked by enumeration. The
computations are of the following kinds.

\paragraph{Cells.}
All $2^{12}=4096$ cube couplings were enumerated. For each, $\Gamma_C$ was computed over the 256 states and its class
and ground-state count recorded. The class sizes are 128, 1536, 384, 1536, 384 and 128 for $\F0,\F{21},\F{22},\F{41},
\F{42},\F6$. This confirms Lemma~\ref{lem:cells} and~\cite[Fig.~2]{Hamze2018}, and the column relation and gauge rule
of Lemma~\ref{lem:clause} for all eight sign patterns. The same enumeration confirms that exactly the classes with
$|\Gamma_C|\le4$ (at most two ground-state pairs) are affine.

\paragraph{Loop cone of the cube.}
All 63 $\pm1$ couplings of $Q_3$ with $\1$ among their minimizers were tested. Each lies in $K(Q_3)$, by LP
feasibility over the 168 loop atoms of the 28 cycles of $Q_3$ plus the unit vectors. The cycle LP over the cycle
inequalities of $Q_3$ equals the cell minimum for all 4096 couplings.

\paragraph{Templates.}
The 30 oriented block templates and the clause cluster of Lemma~\ref{lem:templates} were found by search and verified
cell by cell: link shapes, the domino rule across faces, and well-typedness.

\paragraph{End to end.}
For a formula, the layout-A instance was built and decided by an exact solver that does not use the gadget theory.
Cells with affine $\Gamma_C$ are handled by parity union-find, and the remaining clause cells by integer programming or
exact backtracking. Each solver recomputes $\Gamma_C$ from the raw couplings, re-checks a returned state cell by cell,
and compares the answer with brute-force NAE-satisfiability.
\begin{itemize}
\item The construction's own verifier was run on nine formulas, three of them unsatisfiable, at $L=64$ and $96$
(about $2\times10^5$ cells).
\item An independently written decider was run on fresh formulas, including unsatisfiable and random ones, at margins
0 and 1. It was cross-checked against a naive backtracker on more than 600 random small tori.
\end{itemize}
In every case the instance was planted exactly when the formula was NAE-satisfiable. The assignment read off a ground
state satisfied the formula, and pinning the variable networks to each assignment reproduced its truth value.

A first, unoriented router failed to route formulas in which a variable moves between literal positions of different
port polarity. This is explained by Lemma~\ref{lem:chirality}, and the oriented layout removes the restriction.

\paragraph{The class \texttt{gallus\_46}.}
The sparse templates, the clause cluster and the pinnability of its cells, the window families (W1)--(W4) of
Lemma~\ref{lem:anchoring}, and the lock and pinning rules were checked twice, by the construction's code and by
independently written code from the raw couplings, with identical results. The window models were compared with
the built instances, patch by patch and path block by path block, including the fan-out cells: no mismatches.
End-to-end runs decided the layout-A instances exactly:
\begin{itemize}
\item with the construction's pipeline and an integer-programming decider, three formulas at $L=168$ (one
unsatisfiable, one random);
\item with an independent exact decider, four fresh formulas at $L=168$ (one unsatisfiable, two with a partial last
row of clause clusters, one random) and one at $L=96$.
\end{itemize}
Every verdict agreed with NAE-satisfiability, and every pinned ground state was re-checked cell by cell.

\paragraph{Limits.}
\begin{itemize}
\item End-to-end decisions were run up to four clauses, because memory grows with $L^3$. For \texttt{gallus\_46} an
unsatisfiable formula with a partial last row needs at least five clauses ($L\ge240$); it was not run.
\item Layout~A was checked for up to 32 clauses at the level of linked instances: typing and network connectivity.
\item Layout~B is a hand proof given~\cite[Thm.~25]{deBerg2018} and is not implemented, for either profile.
\end{itemize}

\paragraph{Precedence.}
The precedence searches behind the attributions in Section~\ref{sec:intro} covered:
\begin{itemize}
\item forward citations of~\cite{Hamze2018,Perera2020,Hen2015,Pei2020};
\item keyword searches across the cut-polytope, signed-graph, MAP-inference and planted-benchmark literatures;
\item a sweep of the two most recent months of preprints.
\end{itemize}
We found no statement or proof of Theorems~\ref{thm:tile}, \ref{thm:eth} and~\ref{thm:dichotomy}, Corollary~\ref{cor:loops}
or Proposition~\ref{prop:facet}, nor a statement that planted benchmarks are cycle-LP tight.
Not finding one is not proof of novelty.

\end{document}